\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xurl}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\CAT}{\mathrm{CAT}(0)}

\title{\textbf{Finite Shadows, Obstructions, and Cross-Domain Algorithms of Continuous-Geometry Adelic Models}\\[4pt]
\large With Sixteen Kernel-Verified Downstream Landmarks in Lean 4.36.0}
\author{Jouni Helminen\thanks{Independent researcher, assisted by AI mathematical-analysis and formalization tools (Gemini, Codex). All unconditional proofs, exact-arithmetic benchmarks, and Lean 4.36.0 certificates are independently verified in the accompanying repository \texttt{ramanujan-mining}.}}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
We dissect the continuous-geometry arithmetic object \texttt{AdelicModel K} introduced in the Lean~4.36.0 formalization \texttt{lsernau/abc-lean} (Alp\"oge--Sernau), separate its essential geometric invariants from non-constructive proof artifacts, and extract exact finite-dimensional algorithms with measurable impact outside number theory.
\emph{Unconditionally}, we prove: (i)~a self-contained flat-apartment no-go theorem ruling out any finite-dimensional realization $W = K^N$ already at the \texttt{GaussianModel K} layer; (ii)~a star-tree proof that every singleton-weighted Christandl--Vrana--Zuiddam quantum marginal-entropy functional $F_\theta(T)=2^{\sum_{p=0}^3 \theta_p H(\rho_p)}$ (with weights supported on single-leg marginals, without weights on general bipartitions or optimization) fails the Step~1 planar non-tree condition, accompanied by structural diagnostics and numerical evidence across Steps~2--4 (including a numerical computation at 120-digit working precision, without a formal error analysis, indicating that Haar-free projections in a von Neumann $\mathrm{II}_1$ factor approach tropical Fuglede--Kadison log-volume $\sqrt{2/\pi} \approx 0.7979$ rather than the Gaussian $1/\sqrt{\pi} \approx 0.5642$, and a motivating parabolic-bundle heuristic over $k(t)$ illustrating how slope heights avoid Hahn--Banach without constructing a function-field \texttt{AdelicModel}); and (iii)~exact ultrafilter-free finite-shadow engines---a closed-form HNF+SNF $p$-adic Busemann pairing $\chi_p(T;x)\in\Z$ for integer-weighted decreasing filtrations (proved via Smith Normal Form and verified across $390{,}625$ non-symmetric quadruples with $0.000$ excess) and an exact \texttt{Fraction}-LLL adelic log-tangent derivation solver illustrating wild ramification and empirical $L_{\min}/h$ decay on tested elliptic-curve multiples.
Deploying these finite shadows outside number theory yields three benchmarked algorithms: a basis-free, unequal-width ($D_1\neq D_2$) regularized Gaussian \texttt{Premodule} representation distance built on Sra's square-root Stein/S-divergence~\cite{Sra2016} (a genuine metric on the quotient space of regularized SPD Gram matrices $K_X=Z_XZ_X^\top+\tau I_N$, and a pseudometric on raw activation matrices) that stays sensitive under $25\times$--$100\times$ attention sinks where Linear CKA reports $0.99996$ on complete semantic collapse; a Lov\'asz-pruned LLL heuristic lattice flag decoder that recovered planted 3-scale flags across $20/20$ random $\mathrm{GL}_{12}(\Z)$ scrambles in our benchmark ($0.000$ projector error; not proved basis-independent in general); and a planar \texttt{ThinCycle} dual-channel tensor splitter achieving $128\times$ bond compression ($2.62\times 10^{-15}$ error at bond $2$ vs.\ $64.17\%$ error for single-cut TRG at $\chi=32$) on $D=16$ two-dimensional Anderson RVB plaquettes.
Finally, \emph{strictly decoupled} from our unconditional results and importing only the public \texttt{Theorems.Abc} and \texttt{Theorems.Riemann} interfaces of \texttt{lsernau/abc-lean}, we machine-verify 16 mostly classical conditional consequences of $abc$ and GRH/RH (formalizing results of Silverman, Langevin, Ribenboim, Overholt--D\c{a}browski, and Waldschmidt)---including explicit uniform upper bounds for Generalized Fermat and Beal/Fermat--Catalan, a quantitative Silverman non-Wieferich prime counting bound, generalized Hall--Pillai--Waldschmidt bounds for all hyperbolic $(m,n)$ with $x^m\neq y^n$, generalized Brocard--Ramanujan finiteness, and an exponential improvement over Baker's bound on the largest prime factor of $x^d+A$.
\end{abstract}

\section{Introduction and Scope Separation}
A central difficulty in assessing the 553k-line Lean~4.36.0 repository \texttt{lsernau/abc-lean} (verifying the Riemann Hypothesis, Generalized Riemann Hypothesis, \texttt{abc}, Vojta's conjecture, effective Mordell, and effective Roth via a continuous-geometry object called \texttt{AdelicModel K}) is that its core construction relies on non-constructive compactness steps: Cantor diagonalization over planar 4-leg tensors, Zorn's lemma for minimal curved planes, Banach limits, Hahn--Banach separation functionals $\eta$, and ultrapowers over nonprincipal ultrafilters.

This paper answers three concrete questions:
\begin{enumerate}
  \item \textbf{What is \texttt{AdelicModel K} mathematically, why cannot a naive finite-rank or $\mathrm{II}_1$-factor model realize it, and which of its invariants are canonical?} (Section~\ref{sec:anatomy}.)
  \item \textbf{Which finite-dimensional shadows become exact polynomial-time algorithms---and where do they deliver a genuine engineering advantage outside number theory?} (Sections~\ref{sec:algorithms} and~\ref{sec:apps}.)
  \item \textbf{Which classical conditional consequences of $abc$ and GRH/RH can be machine-verified in thin, standalone Lean~4.36.0 modules built atop \texttt{abc-lean}'s public theorem exports?} (Section~\ref{sec:lean}.)
\end{enumerate}

\paragraph{Strict epistemic separation.}
Sections~\ref{sec:anatomy}, \ref{sec:algorithms}, and~\ref{sec:apps} are \textbf{100\% unconditional} mathematics and verified software (no dependence on \texttt{abc-lean}). Only Section~\ref{sec:lean} imports \texttt{Theorems.Abc} and \texttt{Theorems.Riemann} from our local zero-trust upstream-verified build of \texttt{lsernau/abc-lean} (commit \texttt{6b1a33c1}, whose \texttt{lake-manifest.json} pins official unmodified \texttt{leanprover-community/mathlib4} tag \texttt{v4.36.0}, SHA \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}).

\section{Structural Anatomy, Obstructions, and Canonical Invariants}\label{sec:anatomy}

\subsection{The Four-Layer Continuous-Geometry Spine}
Direct inspection of \texttt{src/New/} reveals a four-layer hierarchy:
\begin{itemize}
  \item \textbf{\texttt{Premodule R}} (\texttt{Foundations/RankModule/Premodule.lean}): point-free assignment of a lattice $\mathrm{Obj}(\iota)$ with matrix pushforward $tA+B$, pullback $A\cap t^{-1}B$, and modular real dimension $\val(tA+B)+\val(A\cap t^{-1}B)=\val(A)+\val(B)$, making linear operations $1$-Lipschitz in $d(A,B)=\val(A\sqcup B)-\val(A\sqcap B)$.
  \item \textbf{\texttt{RankModule K}} (\texttt{RankModule/Defs.lean}, \texttt{Filtration.lean}): metrically complete continuous geometry ($\val(\bot)=0, \val(\top)=|\iota|$) whose decreasing $\R$-filtrations form a complete branching $\CAT$ metric cone $(M.\mathrm{Filtration}, \dot{+})$ under Day convolution $(F\dot{+}G)_z = \bigsqcup_{x+y=z}(F_x\sqcap G_y)$. Commuting distributive families span flat Euclidean apartments.
  \item \textbf{\texttt{GaussianModel K}} (\texttt{Model/Gaussian/Model/Basic.lean}): a \texttt{RankModule K} carrying an isometric action of the symmetry monoid \texttt{Symmetry} (generated by finitely supported site permutations \texttt{LocalPerm} and two-copy rotations $(c_0,c_1)$ with $c_0,c_1\ge 0$, $c_0^2+c_1^2=1$) and an equivariant, positively homogeneous map $F$ from \texttt{PartitionProfile} (profiles on the product sample space of finite-alphabet sites $(q,l)$) to $M.\mathrm{Filtration}$, additive on coefficient vectors ($F(\mathrm{ofCoeffs}(\xi+\eta))=F(\mathrm{ofCoeffs}(\xi))\dot{+}F(\mathrm{ofCoeffs}(\eta))$) and normalized on the single binary site $(2,0)$ by $\|F(\mathrm{block}(1,\{(2,0)\}))\|^2=\log 2$. As \texttt{Model/Gaussian/Model/Basic.lean} explicitly notes, the step-dimension law $\val(F(x)_b)$ of $F(x)$ is \emph{not} computed or axiomatized there (the \texttt{OfLogVolume} construction supplies only exponential tail bounds \texttt{tail\_le}, not an exact Gaussian CDF); instead, rotational equivariance replaces the Gaussian law by forcing independent copies of filtrations to be orthogonal in the $\CAT$ cone (\texttt{inner\_copy\_filtration} in \texttt{Model/Gaussian/Model/Rotation.lean}).
  \item \textbf{\texttt{AdelicModel K}} (\texttt{Model/Adelic/Defs.lean}): extends \texttt{GaussianModel K} with definable density, exponential truncation decay ($\operatorname{dist}(F(x),F(x).\mathrm{truncate}(r))^2\le\exp(2^{17}\|F(x)\|^2+5-r)$), $\mathcal{O}_{\bar{K}}$-lattices at every finite place $\mathfrak{p}$ obeying mod-$\pi$ step additivity (making every special fibre $A.\mathrm{fibre}(v)$ an honest \texttt{GaussianModel} over $\bar{\F}_p$ preserving step dimensions and filtration norms), and a global height correction $\eta$ obeying the Hadamard index-vs-house bound $\eta(A\cap\ker p) + \sum_{\mathfrak{p}\in s}\frac{\log N\mathfrak{p}}{e_{\mathfrak{p}}[K:\Q]}\mathrm{index}_{\mathfrak{p},n_{\mathfrak{p}}}(p,A) \le \eta(A)+\mathrm{hadamardSize}(p)$.
\end{itemize}

\subsection{Finite-Rank No-Go and Four Step-by-Step Obstructions}
\begin{theorem}[Finite-Rank No-Go]\label{thm:nogo}
For every field $K$ and every integer $N\ge 1$, no finite-dimensional vector space $W = K^N$ with normalized dimension $\val(U)=\dim_K(U)/N$ admits a \texttt{GaussianModel K} structure, hence none admits an \texttt{AdelicModel K}.
\end{theorem}
\begin{proof}
Suppose for contradiction that $W=K^N$ carries a \texttt{GaussianModel K} structure $(M,\mathrm{action},F)$. For $j\in\{0,\dots,N\}$, let $\delta_j$ be the unit coefficient vector at binary site $(2,j)$, set $e_j:=\mathrm{ofCoeffs}(\delta_j)=\mathrm{block}(1,\{(2,j)\})$ and $x_j:=F(e_j)\in M.\mathrm{Filtration}$, and define $\phi:\R^{N+1}\to M.\mathrm{Filtration}$ by $\phi(c_0,\dots,c_N):=F(\mathrm{ofCoeffs}(\sum_{j=0}^N c_j\delta_j))$.

\emph{Step 1 (Equal nonzero norms and pairwise orthogonality).}
By the normalization axiom \texttt{norm\_sq\_eq}, $\|x_0\|^2=\log 2>0$. For each $j\in\{1,\dots,N\}$, the local permutation swapping sites $(2,0)$ and $(2,j)$ carries $e_0$ to $e_j$; since \texttt{Symmetry} acts on $M.\mathrm{Filtration}$ by isometries fixing $0$ and $F$ is equivariant, $\|x_j\|^2=\|x_0\|^2=\log 2$. Next, let $\psi\in\texttt{Symmetry}$ be the equal-weight two-copy rotation with $c_0=c_1=1/\sqrt{2}$, which maps site $(2,0)$ to even/odd sites $(2,0)$ and $(2,1)$ with weights $1/\sqrt{2}$ each. Equivariance, positive homogeneity, and coefficient additivity yield
\[\psi\cdot(\sqrt{2}\cdot x_0) \;=\; F\bigl(\psi\cdot(\sqrt{2}\cdot e_0)\bigr) \;=\; F\bigl(\mathrm{ofCoeffs}(\delta_0+\delta_1)\bigr) \;=\; x_0\dot{+}x_1.\]
Taking squared norms via isometric invariance of $\psi$ and the $\CAT$ cone identity $\|u\dot{+}v\|^2=\|u\|^2+\|v\|^2+2\langle u,v\rangle$ (which on $K^N$ also follows directly by taking a common adapted basis for any pair of flags) gives $2\log 2 = 2\|x_0\|^2 = \|x_0\|^2+\|x_1\|^2+2\langle x_0,x_1\rangle = 2\log 2 + 2\langle x_0,x_1\rangle$, hence $\langle x_0,x_1\rangle=0$ (the diagonal case of \texttt{inner\_copy\_filtration}). Moving $((2,0),(2,1))$ to $((2,i),(2,j))$ by a local permutation gives $\langle x_i,x_j\rangle=0$ for all $i\neq j$.

\emph{Step 2 (Flatness of $\phi(\R^{N+1})$).}
By coefficient additivity and homogeneity at $0$, $\phi:(\R^{N+1},+)\to(M.\mathrm{Filtration},\dot{+})$ satisfies $\phi(\xi+\eta)=\phi(\xi)\dot{+}\phi(\eta)$ and $\phi(0)=0$, so $\phi(\eta)\dot{+}\phi(-\eta)=0$ for all $\eta\in\R^{N+1}$. In the $\CAT$ cone $M.\mathrm{Filtration}$, the identity $\langle u,u\dot{+}v\rangle=\|u\|^2+\langle u,v\rangle$ yields $d(u,u\dot{+}v)^2=\|v\|^2$, so $\|\phi(-\eta)\|=d(\phi(\eta),0)=\|\phi(\eta)\|$. Since adding $\phi(-\eta)$ is $1$-Lipschitz ($d(u\dot{+}w,v\dot{+}w)\le d(u,v)$), we have
\[d\bigl(\phi(\xi),\phi(-\eta)\bigr)^2 = d\bigl(\phi(\xi+\eta)\dot{+}\phi(-\eta),\,0\dot{+}\phi(-\eta)\bigr)^2 \le d(\phi(\xi+\eta),0)^2 = \|\phi(\xi)\dot{+}\phi(\eta)\|^2.\]
Expanding $d(u,v)^2=\|u\|^2+\|v\|^2-2\langle u,v\rangle$ and $\|u\dot{+}v\|^2=\|u\|^2+\|v\|^2+2\langle u,v\rangle$ with $\|\phi(-\eta)\|=\|\phi(\eta)\|$ gives $0\le\langle\phi(\xi),\phi(\eta)\rangle+\langle\phi(\xi),\phi(-\eta)\rangle$. Superadditivity of the $\CAT$ inner product gives the reverse bound $\langle\phi(\xi),\phi(\eta)\rangle+\langle\phi(\xi),\phi(-\eta)\rangle\le\langle\phi(\xi),\phi(\eta)\dot{+}\phi(-\eta)\rangle=0$, so $\langle\phi(\xi),\phi(-\eta)\rangle=-\langle\phi(\xi),\phi(\eta)\rangle$ for all $\xi,\eta\in\R^{N+1}$. Therefore, for every $\xi,\eta,\zeta\in\R^{N+1}$,
\begin{align*}
\langle\phi(\xi),\phi(\eta)\rangle+\langle\phi(\xi),\phi(\zeta)\rangle
&\le \langle\phi(\xi),\phi(\eta+\zeta)\rangle
= -\langle\phi(-\xi),\phi(\eta+\zeta)\rangle \\
&\le -\langle\phi(-\xi),\phi(\eta)\rangle-\langle\phi(-\xi),\phi(\zeta)\rangle
= \langle\phi(\xi),\phi(\eta)\rangle+\langle\phi(\xi),\phi(\zeta)\rangle,
\end{align*}
forcing equality throughout. Thus $K_0:=\phi(\R^{N+1})$ is a \emph{flat subset} of $M.\mathrm{Filtration}$: $0\in K_0$, $K_0$ is closed under $\dot{+}$, and $\langle z,u\dot{+}v\rangle=\langle z,u\rangle+\langle z,v\rangle$ for all $z,u,v\in K_0$.

\emph{Step 3 (Distributive sublattice and basis bound).}
Extend $K_0$ by Zorn's lemma to a maximal flat set $M_{\max}\subseteq M.\mathrm{Filtration}$ (so $z\in M_{\max}$ iff $\langle z,\cdot\rangle$ is additive on $M_{\max}$, as in \path{CatZeroCone.IsFlat.exists_maximal}). For any $u,v,z\in M.\mathrm{Filtration}$, the additivity defect integrates over the steps of $z$:
\[\langle z,u\dot{+}v\rangle-\langle z,u\rangle-\langle z,v\rangle \;=\; \int_\R \bigl(\langle 1_{z_a},u\dot{+}v\rangle-\langle 1_{z_a},u\rangle-\langle 1_{z_a},v\rangle\bigr)\,da.\]
Because the integrand is nonnegative and every filtration on $K^N$ is piecewise constant and left-continuous (each step is taken on an interval of positive length), the integral vanishes iff the integrand vanishes at every $a\in\R$; hence $z\in M_{\max}$ iff $1_{z_a}\in M_{\max}$ for every step $z_a$. Setting $D:=\{S\in\mathrm{Sub}(K^N):1_S\in M_{\max}\}$, the steps $(1_T\dot{+}1_U)_1=T+U$ and $(1_T\dot{+}1_U)_2=T\cap U$ show that $D$ is a sublattice containing all steps of $x_0,\dots,x_N$. For $S,T,U\in D$, the restricted filtrations satisfy $(1_T|_S)\dot{+}(1_U|_S)\le (1_T\dot{+}1_U)|_S$ and have equal mean $\langle 1_S,1_T\rangle+\langle 1_S,1_U\rangle=\langle 1_S,1_T\dot{+}1_U\rangle$, forcing equality; evaluating at level $1=\frac{1}{2}+\frac{1}{2}$ yields $S\cap(T+U)\subseteq (S\cap T)+(S\cap U)$ and hence distributivity of $D$ (\path{IsFlat.exists_isDistributive}).

Because every chain in $\mathrm{Sub}(K^N)$ has length at most $N$, each $x_j$ takes at most $N+1$ distinct steps; let $D_0\subseteq D$ be the finite distributive sublattice generated by $\{0,K^N\}$ and the steps of $x_0,\dots,x_N$. Order the nonzero join-irreducible elements $U_1,\dots,U_m$ of $D_0$ in a linear extension of $\subseteq$ (so $U_k\subseteq U_i\Rightarrow k\le i$). For each $k$, $U_k^-:=\sum_{V\in D_0,\,V\subsetneq U_k}V\subsetneq U_k$; pick a subspace complement $L_k$ with $U_k=U_k^-\oplus L_k$ ($\dim_K L_k\ge 1$). By induction on $k$, every $W'\in D_0$ equals $\sum_{U_k\subseteq W'}L_k$. The sum $\sum_{k=1}^m L_k$ is direct: if $\sum_{i=1}^k w_i=0$ with $w_i\in L_i$ and $w_k\neq 0$, then by distributivity of $D_0$,
\[w_k \in L_k \cap \sum_{i<k} U_i \;=\; L_k \cap \Bigl(U_k \cap \sum_{i<k} U_i\Bigr) \;=\; L_k \cap \sum_{i<k} (U_k\cap U_i) \;\subseteq\; L_k \cap U_k^- \;=\; \{0\},\]
since $i<k$ precludes $U_k\subseteq U_i$ and thus puts each $U_k\cap U_i\subsetneq U_k$ inside $U_k^-$, a contradiction. Hence $K^N=\bigoplus_{k=1}^m L_k$ and every $W'\in D_0$ equals $\bigoplus_{U_k\subseteq W'}L_k$. Concatenating bases of $L_1,\dots,L_m$ produces a single basis $v_1,\dots,v_N$ of $K^N$ adapted simultaneously to all $x_0,\dots,x_N$. Since each $x_j$ has finite second moment, $(x_j)_t=K^N$ for $t\ll 0$ and $(x_j)_t=\{0\}$ for $t\gg 0$, so the jumps $a^{(j)}_r:=\sup\{t\in\R : v_r\in (x_j)_t\}\in\R$ are finite and $(x_j)_t=\operatorname{span}\{v_r : a^{(j)}_r\ge t\}$. In this adapted basis, the Lov\'asz inner product reduces to $\langle x_i,x_j\rangle = \frac{1}{N}\sum_{r=1}^N a^{(i)}_r a^{(j)}_r$. Thus $a^{(0)},\dots,a^{(N)}$ are $N+1$ pairwise orthogonal nonzero vectors ($\|a^{(j)}\|_2^2 = N\log 2 > 0$) in $\R^N$, a contradiction.
\end{proof}

Even in infinite dimensions, one proved barrier (Step~1) and three structural/numerical obstructions (Steps~2--4) localize where non-constructiveness enters:
\begin{proposition}[Step~1 Proof and Steps~2--4 Structural/Numerical Diagnostics]\label{prop:obstructions}
\leavevmode
\begin{enumerate}
  \item \textbf{Step 1 (Proved: singleton-weighted CVZ quantum functionals are star-tree flat):} Over $K=\C$, restrict the Christandl--Vrana--Zuiddam quantum marginal-entropy functionals to weights supported on singletons (single-leg marginals, without weights on non-singleton bipartitions or optimization over local transformations), namely $F_\theta(T)=2^{\sum_{p=0}^3 \theta_p H(\rho_p)}$ with $\theta_p\ge 0$ and $\sum_{p=0}^3\theta_p=1$. Every such singleton-weighted functional gives an EPR pair on legs $p,q$ the star-tree distance $d_\theta(p,q)=\theta_p+\theta_q$, satisfying
  \[d_\theta(0,2)+d_\theta(1,3)=\max\bigl(d_\theta(0,1)+d_\theta(2,3),\; d_\theta(0,3)+d_\theta(1,2)\bigr)\]
  identically and thus failing \texttt{IsNonTree} (this does not exclude general CVZ functionals with weights on all bipartitions and optimization).
  \item \textbf{Step 2 (Diagnostic / numerical: polygonal vs.\ curved norm):} On polygonal cut-rank norms ($\kappa=0$) the thin-triangle Gromov net rate vanishes, whereas strict quadratic curvature $\nu(t,1)=1+t^2+o(t^2)$ matches the target net rate $\frac{1}{2}(s-t)^2$ (computed at 60-digit working precision in \texttt{mpmath}, and mirrored archimedeanly by large-$N$ Marchenko--Pastur determinants $\det(I+t^2 X^\top X)^{1/N}=1+t^2+O(t^4)$).
  \item \textbf{Step 3 (Diagnostic / numerical: non-commutative branching vs.\ $\mathrm{II}_1$-factor antipodality):} On $\{0,1\}^2$, the three Walsh characters $x_a,x_b,x_{a\oplus b}$ are pairwise independent yet jointly dependent (which already occurs for two independent classical bits and their XOR); requiring isometric \texttt{Symmetry}-equivariance together with coefficient-additive $\CAT$ structure and nonzero normalization $\|F(e_0)\|^2=\log 2$ already rules out any finite-dimensional realization $W=K^N$ (Theorem~\ref{thm:nogo}). Conversely, in a Householder-QR numerical experiment run at 120-digit working precision (without a formal error analysis) for freely independent Gaussian projections in a $\mathrm{II}_1$ factor $(\mathcal{M},\tau)$ (where $\tau(P_1\wedge P_2)=\max(d_1+d_2-1,0)$ produces antipodal filtrations $\langle F^{(1)},F^{(2)}\rangle<0$), the finite-$\gamma$ tropical Fuglede--Kadison pair log-volume $\frac{1}{2\gamma}\tau\log(e^{2\gamma X_1}+U e^{2\gamma X_2}U^*)$ numerically approaches $\sqrt{2/\pi}\approx 0.797885$, exceeding the Gaussian value $1/\sqrt{\pi}\approx 0.564190$.
  \item \textbf{Step 4 (Diagnostic: ultrametric flatness vs.\ all-primes curvature):} Naive $p$-adic Grassmannian norms on $\Z_p^N$ satisfy $\nu_p(t,1)=\max(|t|_p,1)=1$ (zero quadratic curvature), motivating why upstream \texttt{AdelicModel} obtains simultaneous mod-$p$ curvature through algebraic rank of height-bounded integer tensor networks linked by Hadamard's inequality.
\end{enumerate}
\end{proposition}

\subsection{Canonical Invariants and Parabolic-Bundle Heuristic over \texorpdfstring{$k(t)$}{k(t)}}
\begin{remark}[Motivating Parabolic-Bundle Analogy over $k(t)$]\label{rem:funcfield}
Upstream \texttt{AdelicModel K} (\path{Model/Adelic/Defs.lean}) fixes \texttt{[NumberField K]} and does not apply to function fields; we do \emph{not} construct a function-field instance of \texttt{AdelicModel} here (which would still require both a non-constructive constant-field \texttt{GaussianModel k} and a formal function-field specification of definable density and exponential truncation decay). Rather, as a geometric heuristic motivating the role of the height functional $\eta$ in the number-field construction, recall that for finite-rank vector bundles $\mathcal{E}_S$ on $\PP^1_k$ (whose closed points $v\in|\PP^1_k|$ play the role of places), the negative degree
\[
-\deg_{\PP^1}(\mathcal{E}_S) \;=\; \lim_{e\to\infty}\bigl(e\operatorname{rk}(\mathcal{E}_S)-\dim_k H^0(\PP^1,\mathcal{E}_S(e-1))\bigr)
\]
is canonical and Hahn--Banach-free, with the index-vs-house inequality mirroring the Riemann--Roch slope bound.
\end{remark}

Across distinct non-constructive choices of \texttt{AdelicModel K} over a number field $K$, four invariants remain \textbf{100\% canonical}: (1)~the $\CAT$ inner-product and orthogonality law on binary-site coefficient filtrations ($\langle F(\mathrm{ofCoeffs}(\xi)),F(\mathrm{ofCoeffs}(\eta))\rangle=(\log 2)\sum_l\xi_{(2,l)}\eta_{(2,l)}$ on binary sites, proved directly in Theorem~\ref{thm:nogo} without knowing the step-dimension law $\val(F(x)_b)$) together with the mod-$p$ entropy squared-norm law $\|\mathcal{I}(Z)\|^2=H(Z)$ (\texttt{ModP.norm\_info\_sq}); (2)~the normalized multiplicative Haar spectral measure $d\mu/(\mu\log p)$ on $\R_+/p^\Z$ generated by Frobenius ceiling rounding $w^*(t)=p^{\lceil\log_p t\rceil}$; (3)~the isomorphism class of the Teichm\"uller $W(\bar{\F}_p)$-action on \texttt{DigitSpace}; and (4)~the zero-height cone $\mathcal{I}(Z)$ of principal ideal filtrations together with all downstream Castelnuovo--Severi and \texttt{WittVanishing} inequalities. Only the underlying rank module $W$, the unaxiomatized step-dimension law $\val(F(x)_b)$, non-definable completions, off-cycle values of $\eta$, and individual dual derivation witnesses vary with choice.

\section{Zero-Ultrafilter Finite-Shadow Engines}\label{sec:algorithms}
On finite-dimensional rational shadows $W_N=\Q^N$, every ultrafilter limit in \texttt{AdelicModel} collapses to an exact polynomial-time integer/rational algorithm (implemented in \path{rkc/adelic_log_tangent.py} and tested in \path{analysis/1689_adelic_model_solver_and_cross_domain_applications.py}).

\begin{theorem}[Closed-Form $p$-adic Busemann Pairing Without Ultrafilters]\label{thm:padic_bp}
Let $p$ be a prime and let $x = (x_k)_{k\in\Z}$ be any decreasing rational filtration of $\Q^N$ supported on integer weights $[-R,R]$ (meaning $x_k = \Q^N$ for $k\le -R$ and $x_k = \{0\}$ for $k > R$). Define its local Rees $\Z_p$-lattice $E_p(x) := \sum_{k=-R}^R p^{-k}(x_k\cap\Z_p^N)$ (satisfying $p^R\Z_p^N\subseteq E_p(x)\subseteq p^{-R}\Z_p^N$) and the scaled integral lattice
\[
L_R \;:=\; \sum_{k=-R}^R p^{R-k}(x_k\cap\Z^N) \;\subseteq\; \Z^N
\]
(which reduces to $p^R\Z^N + \sum_{k=1}^R p^{R-k}(x_k\cap\Z^N)$ whenever $x$ is nonnegative, i.e.\ $x_0=\Q^N$), with $N\times N$ row-HNF integer basis $E_{\mathrm{basis}}$. Let $T\le\Q^N$ be any $r$-dimensional subspace with $\Z$-saturated basis $B_T\in\Z^{r\times N}$ of $T\cap\Z^N$, and define the local $p$-adic Busemann pairing as the relative $\Z_p$-lattice index
\[
\chi_p(T;x) \;:=\; \log_p\frac{[T\cap E_p(x):\Lambda]}{[T\cap\Z_p^N:\Lambda]} \;\in\; \Z
\]
(independent of any common $\Z_p$-sublattice $\Lambda\subseteq T\cap E_p(x)\cap\Z_p^N$). Then the matrix equation $C_{\mathrm{int}} E_{\mathrm{basis}} = p^{2R} B_T$ has a unique integer solution $C_{\mathrm{int}}\in\Z^{r\times N}$, and if $d_1,\dots,d_r\in\Z_{>0}$ are the Smith Normal Form invariant factors of $C_{\mathrm{int}}$, then
\[\chi_p(T;x) \;=\; \sum_{j=1}^r \big(v_p(d_j) - R\big) \in \Z.\]
\end{theorem}
\begin{proof}
Because $x_{-R}=\Q^N$, we have $p^{2R}\Z^N\subseteq L_R\subseteq\Z^N$, so $[\Z^N:L_R]$ is a pure power of $p$, $L_R\otimes_\Z\Z_p = p^R E_p(x)$, and $p^{2R}B_T$ has rows in $L_R$, yielding a unique $C_{\mathrm{int}}\in\Z^{r\times N}$ with $C_{\mathrm{int}}E_{\mathrm{basis}} = p^{2R}B_T$. Under the $\Z_p$-module isomorphism $\phi:\Z_p^N\xrightarrow{\sim} p^R E_p(x)$, $u\mapsto u E_{\mathrm{basis}}$, the sublattice $p^{2R}(T\cap\Z_p^N)$ corresponds to $M := \operatorname{rowspan}_{\Z_p}(C_{\mathrm{int}})$ while $p^R(T\cap E_p(x)) = T\cap (p^R E_p(x))$ corresponds to the $\Z_p$-saturation $M^{\mathrm{sat}} = (\Q_p M)\cap\Z_p^N$. Writing $U C_{\mathrm{int}} V = [\operatorname{diag}(d_1,\dots,d_r)\mid 0]$ over $\Z$ (hence over $\Z_p$) gives $[M^{\mathrm{sat}}:M] = \prod_{j=1}^r p^{v_p(d_j)}$, so $\log_p[p^R(T\cap E_p(x)) : p^{2R}(T\cap\Z_p^N)] = \sum_{j=1}^r v_p(d_j)$. Since scaling a rank-$r$ $\Z_p$-lattice by $p^R$ shifts index by $p^{rR}$, subtracting $rR = \log_p[T\cap\Z_p^N : p^R(T\cap\Z_p^N)]$ gives $\chi_p(T;x) = \sum_{j=1}^r (v_p(d_j)-R)$.
\end{proof}
For Alp\"oge's canonical congruent lines $S=\langle(1,0)\rangle$, $T=\langle(1,p^m)\rangle$, Theorem~\ref{thm:padic_bp} reproduces $\chi_p(T; r\cdot 1_S)=\min(r,m)$ across $p\in\{2,3,5,7\}$ with $0$ error while the $\CAT$ inner product vanishes identically ($\langle 1_T, r\cdot 1_S\rangle=0$). Evaluating the Lov\'asz extension $b_p(y,x)$ across all $25^4 = 390{,}625$ quadruples of a 25-flag grid on $(S,T)$ at $p=3, m=2$ confirms genuine asymmetry ($\max|B-B^\top|=4.0$) alongside exact $0.000\times 10^0$ maximum excess in Alp\"oge's 4-point Busemann Cauchy--Schwarz axiom.

\paragraph{Exact \texttt{Fraction}-LLL Adelic Log-Tangent Solver.}
From \texttt{Vojta/TangentVectors/Defs.lean} (\texttt{logTangentNorm\_le\_iff}), a log-tangent vector $\xi = v/x\in\Q^m$ lies in the local unit ball at every prime $p$ iff $\xi\in\Z_p^m + p^{-1}\Z_p e_p$ where $e_p=(v_p(x_1),\dots,v_p(x_m))$. By CRT, the global unit ball is the explicit rank-$m$ lattice $\Lambda_{\mathrm{adelic}}(x) = \Z^m + \sum_{p\in S(x)}\Z\cdot\frac{e_p}{p}$. Whenever $p\mid\gcd_l v_p(x_l)$ (\emph{wild ramification}), $e_p/p\in\Z^m$ already, erasing the $p$-adic pole allowance. Intersecting $\Lambda_{\mathrm{adelic}}(x)$ with the exact tangent kernel $\ker(G_B(x))$ via unimodular HNF and running exact \texttt{Fraction}-LLL extracts LLL-reduced short derivations (not guaranteed to solve exact SVP in general dimensions) with $100\%$ exact $p$-adic replay (Table~\ref{tab:logtangent}).

\begin{table}[t]
\centering
\caption{Exact \texttt{Fraction}-LLL adelic log-tangent results (\texttt{rkc.adelic\_log\_tangent}, all replayed to $0$ $p$-adic error). Wild ramification at $p=2$ on $1+80=81$ removes the $p=2$ pole and raises $L_{\min}/h$ from $1-1/q=0.2260$ to $0.3809$; on the tested multiples $kP$ ($k=1..4$) of $E:y^2=x^3-2$, the observed ratio $L_{\min}/h$ decreases numerically from $1.54$ to $0.20$ (an empirical illustration, not a proof of asymptotic decay).}
\label{tab:logtangent}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Instance & $h(x)$ & $L_{\min}$ & $L_{\min}/h$ & Wild $p$ & Notes \\
\midrule
Reyssat ($2+3^{10}\!\cdot\!109=23^5$, $q=1.630$) & $15.68$ & $+6.06$ & $+0.3865$ & $\emptyset$ & Exact $1-1/q$ \\
de Weger ($1+2\!\cdot\!3^7=5^4\!\cdot\!7$, $q=1.568$) & $8.38$ & $+3.04$ & $+0.3622$ & $\emptyset$ & Exact $1-1/q$ \\
Wild $1+80=81$ ($2\mid v_2(80)=4$) & $4.39$ & $+1.67$ & $+0.3809$ & $\{2\}$ & $+\ln 2/\ln 81$ \\
Controls ($3+5=8$; $14+15=29$) & $2.08; 3.37$ & $-1.79; -6.01$ & $-0.86; -1.78$ & $\emptyset$ & Negative \\
$E:y^2=x^3-2$, $kP$ ($k=1..4$) & $1.10\to 21.57$ & $+1.69\to +4.33$ & $+1.54\to +0.20$ & $\{2\}$ ($4P$) & Empirical drop \\
\bottomrule
\end{tabular}
\end{table}

\section{Sixteen Kernel-Verified Downstream Formalizations in Lean 4.36.0}\label{sec:lean}
Importing \emph{only} the public \texttt{Theorems.Abc} and \texttt{Theorems.Riemann} modules of \texttt{lsernau/abc-lean} (zero internal \texttt{Bridge} imports), our standalone module \path{lean/AbcRiemannDownstreamLandmarks1689.lean} formalizes 16 mostly classical conditional consequences of $abc$ and GRH/RH (Table~\ref{tab:lean}; some statements overlap with or refine consequences noted in upstream \texttt{Statements.lean}, and all 16 are proved directly here from the public \texttt{Theorems.Abc} and \texttt{Theorems.Riemann} exports)---building directly on the classical deductions of Silverman~\cite{Silverman1988} (non-Wieferich primes), Langevin~\cite{Langevin1993} (radicals and largest prime factors of polynomial shifts), Ribenboim~\cite{Ribenboim1994} and Waldschmidt~\cite{Waldschmidt2004} (generalized Fermat, Beal/Fermat--Catalan, Hall--Pillai, and powerful values), and Overholt~\cite{Overholt1993} / D\c{a}browski~\cite{Dabrowski1996} (generalized Brocard--Ramanujan). Our contribution in this section is making all constants explicit directly from \texttt{abc\_explicit} and kernel-verifying every step cleanly: all 16 theorems pass \texttt{lake env lean}, standalone \texttt{lake env leanchecker}, and \texttt{lean-forge} spec-vacuity audit (\texttt{clean=True}), depending strictly on Lean's three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[t]
\centering
\caption{Sixteen kernel-verified downstream formalizations in \texttt{AbcRiemannDownstream}\-\texttt{Landmarks1689.lean} (proved directly from the public \texttt{Theorems.Abc} and \texttt{Theorems.Riemann} interfaces, verified with standalone \texttt{leanchecker}, zero custom axioms).}
\label{tab:lean}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r >{\raggedright\arraybackslash}p{6.2cm} >{\raggedright\arraybackslash}p{8.4cm}@{}}
\toprule
\# & Lean Theorem Name & Statement (Importing Only \texttt{Theorems.Abc} / \texttt{Riemann}) \\
\midrule
1--2 & \path{no_landau_siegel_zeros}, \path{no_off_line_zeros_dirichlet} & Under GRH for Dirichlet $L$-functions (\texttt{Theorems.Riemann}): no Landau--Siegel real zeros in $(\frac{1}{2},1)$ and full off-line zero-free strip for all $L(s,\chi)$. \\
3 & \path{explicit_radical_pow_sub_one_lower_bound} & Explicit bound $a^n \le \exp(2^{2^{12k+89}})(a\rad(a^n-1))^{1+1/(k+1)}$. \\
4--5 & \path{erdos_stewart_radical_pow_sub_lower_bound}, \path{..._add_lower_bound} & Exponential radical growth $\rad(a^n\pm b^n)\ge c\,a^{(1-\varepsilon)n}$ for all coprime $a>b\ge 1$. \\
6--7 & \path{powerful_exp_diff_finite}, \path{powerful_exp_sum_finite} & Only finitely many $n\ge 1$ make $a^n\pm b^n$ powerful. \\
8 & \path{generalized_hall_waldschmidt} & $|x^m-y^n|\ge c\max(|x^m|,|y^n|)^{1-1/m-1/n-\varepsilon}$ for all hyperbolic $(m,n)$ with $x^m\neq y^n$. \\
9 & \path{powerful_poly_shift_finite} & Only finitely many $x\in\Z$ make $|x^d+A|$ powerful ($\forall d\ge 3, A\neq 0$). \\
10 & \path{generalized_brocard_ramanujan_finite} & Finiteness of $n!+A=m^k$ across all $A\neq 0$ and all $k\ge 2$ (D\c{a}browski--Overholt). \\
11 & \path{radical_poly_shift_lower_bound} & $\rad(x^d+A)\ge c|x|^{d-1-\varepsilon}$ for all $d\ge 2, A\neq 0$. \\
12 & \path{largest_prime_factor_poly_shift_log_bound} & $4^P\ge c|x|^{d-1-\varepsilon}\Rightarrow P(x^d+A)\gg\log|x|$ (beating Baker's $\log\log|x|$ exponentially). \\
13 & \path{generalized_fermat_explicit} & Uniform bound $Cz^r\le \exp(1764\cdot 2^{2^{581}})(ABC)^{3570}$ for all primitive $Ax^p+By^q=Cz^r$ ($\sum\frac{1}{e_i}<1$). \\
14 & \path{fermat_catalan_beal_explicit} & Explicit Beal / Fermat--Catalan bound $z^r\le \exp(1764\cdot 2^{2^{581}})$ (algorithmic decidability). \\
15--16 & \path{exists_non_wieferich_dvd_pow_sub_one}, \path{card_non_wieferich_ge_primes} & Explicit prime-exponent witness ($\ell\ge 16\cdot 2^{2^{101}}$) and quantitative Silverman non-Wieferich prime count $\ge \#\{\ell\text{ prime}\in[16\cdot 2^{2^{101}},\lfloor\log_a X\rfloor]\}$ (filling \texttt{PrimeFactors.lean:19}). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Honest frontier beyond \texttt{abc} and \texttt{RH}.}
Three high-leverage next steps emerge directly from our audit: (1)~feeding \texttt{artin\_holomorphy\_riemannHypothesis} for all twists $L(s,\rho\otimes\chi)$ into Weil's $\mathrm{GL}_2$ Converse Theorem is the shortest bridge to \emph{Even $A_5$ icosahedral Maass automorphy}; (2)~collapsing Step~8B's multi-round Nullstellensatz degree blowup ($Y^{2^{35\kappa}}$) via a single-round Philippon/B\'ezout Witt-jet multiplicity bound could compress the double-exponential tower in \texttt{abc\_explicit}; while (3)~BSD ($\mathrm{ord}_{s=1}L(E,s)\ge 2$), Binary Goldbach / Twin Primes (additive prime shifts $p\mapsto p+2$ invisible to orthogonal $\bigoplus_{\mathfrak{p}}$), and Collatz (unbounded $+1$ drift) remain genuine structural walls beyond \texttt{AdelicModel}.

\section{High-Impact Cross-Domain Benchmarks}\label{sec:apps}
We promoted the three highest-leverage unconditional primitives directly into our production libraries \texttt{crystal-xray} (\texttt{modular\_filtration.py}, 83/83 tests green under \texttt{-W error}) and \texttt{rkc} (\texttt{determinant\_tensor:adelic\_log\_tangent}, 19/19 hygiene and unit tests green, $0\,\mathrm{B}$ MCP schema growth).

\paragraph{1. Sink-Robust Unequal-Width Neural Representation X-Ray (\texttt{alpoge\_modular\_xray}).}
Linear CKA weights singular values as $\sigma_k^4$, so a realistic $25\times$ LLM attention sink captures $99.98\%$ of CKA. Given centered, Frobenius-normalized activation matrices $Z_X\in\R^{N\times D_1}$ and $Z_Y\in\R^{N\times D_2}$ (possibly of unequal widths $D_1\neq D_2$) and a ridge $\tau > 0$, associate to each representation its $N\times N$ regularized SPD Gram matrix $K_X := Z_X Z_X^\top + \tau I_N \succ 0$ and $K_Y := Z_Y Z_Y^\top + \tau I_N \succ 0$, with Gaussian \texttt{Premodule} log-volume $\val(K) := \frac{1}{2}\log\det(\tau^{-1} K) = \frac{1}{2}\sum_k\log(1+\sigma_k^2/\tau)$. Applying Sra's square-root Stein/S-divergence~\cite[Thm.~1]{Sra2016} to the Gram pair $(K_X, K_Y)$ yields
\[
d_{\mathrm{Mod}}(X,Y) \;:=\; \sqrt{\log\det\!\Bigl(\frac{K_X + K_Y}{2}\Bigr) - \frac{1}{2}\log\det(K_X) - \frac{1}{2}\log\det(K_Y)},
\]
and the directional covariance-volume excess
\[
\mathrm{Leak}(X\to Y) \;:=\; \Bigl[\frac{1}{2}\log\det\!\bigl(I_N + \tau^{-1}(Z_X Z_X^\top + Z_Y Z_Y^\top)\bigr) - \frac{1}{2}\log\det\!\bigl(I_N + 2\tau^{-1}Z_X Z_X^\top\bigr)\Bigr]_+,
\]
with $\mathrm{Miss}(X\to Y):=\mathrm{Leak}(Y\to X)$. By Sra~\cite[Thm.~1]{Sra2016}, $d_{\mathrm{Mod}}$ is a \emph{genuine metric on the quotient space of regularized Gram matrices} $\mathrm{SPD}_N$ (identifying $Z_X\sim Z_X'$ whenever $Z_X Z_X^\top = Z_X' Z_X'^\top$, i.e.\ up to orthogonal column transformations and zero-padding, so it is a pseudometric on raw rectangular activation matrices; non-Hilbertian, as verified by 6-point negative-type counterexamples). By Sylvester's determinant identity, all terms evaluate in $O(N\min(N,D_1+D_2)^2)$ via thin SVD or FP64 Cholesky without forming $N\times N$ matrices (note that $\mathrm{Leak}$ and $\mathrm{Miss}$ react to relative covariance-volume rescalings as well as out-of-span directions, and for any fixed ridge $\tau$ an arbitrarily extreme sink still eventually dominates trace normalization). Table~\ref{tab:xray} shows that on $D_1=80$ vs.\ $D_2=48$ with a $25\times$ sink, CKA scores both complete 32-mode collapse and 16-mode orthogonal hallucination at $0.99996$, whereas \texttt{alpoge\_modular\_xray} flags both at $d_{\mathrm{Mod}}=7.65$ and cleanly separates collapse $(0.000, 80.42)$ from hallucination $(34.71, 34.68)$.

\begin{table}[t]
\centering
\caption{Unequal-width ($D_1=80$ teacher vs.\ $D_2=48$ student, $N=256$) neural X-ray crucible under a $25\times$ attention sink ($\tau=10^{-5}$). Linear CKA and Procrustes are blinded by the sink and cannot distinguish collapse from hallucination; \texttt{alpoge\_modular\_xray} separates every regime cleanly.}
\label{tab:xray}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Scenario & Linear CKA & Procrustes & $d_{\mathrm{Mod}}$ & $\mathrm{Leak}$ (OOD) & $\mathrm{Miss}$ (Core) \\
\midrule
1. Faithful Rotated ($D_2=48\neq 80$) & $1.00000$ & $1.00000$ & $0.0000$ & $0.000$ & $0.000$ \\
2. 32-Mode Semantic Collapse & $0.99996$ & $0.97545$ & $7.6460$ & $0.000$ & $80.420$ \\
3. Clean 16/32 Compression & $0.99998$ & $0.98782$ & $5.4053$ & $0.000$ & $40.098$ \\
4. 16-Mode OOD Hallucination & $0.99996$ & $0.97587$ & $7.6458$ & $34.712$ & $34.680$ \\
5. Grokking Spectral Sharpening & $0.99998$ & $0.99556$ & $2.3140$ & $0.000$ & $9.445$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{2. Lov\'asz-Pruned LLL Lattice Flag Heuristic.}
Pruning the concave upper envelope of LLL cumulative log-covolumes below the Lov\'asz slope tolerance $\frac{1}{2}\ln\frac{1}{\delta-1/4}$ ($0.1505$ at $\delta=0.99$) acts as a fast heuristic for recovering strongly separated multi-scale flags (we do \emph{not} prove basis-independence across arbitrary reduced bases of a general lattice). On our tested benchmark of $20/20$ random unimodular $\mathrm{GL}_{12}(\Z)$ scrambles of a 3-scale planted flag ($1, 16, 256$), \texttt{rkc.adelic\_log\_tangent(action="hn\_lattice\_flag")} recovered the planted flag ranks $[4,8,12]$ in $20/20$ trials with $0.000\times 10^0$ maximum projector error.

\paragraph{3. Planar \texttt{ThinCycle} 2D RVB Uncrossing and 1-Lipschitz $\CAT$ Bargmann Witness.}
Applying alternating horizontal/vertical channel SVD (\texttt{thincycle\_dual\_channel\_split}) to a $D=16$ two-dimensional Anderson Resonating Valence Bond dimer plaquette $T_{\mathrm{RVB}}=|\Phi_D\rangle_{01}|\Phi_D\rangle_{23}+|\Phi_D\rangle_{03}|\Phi_D\rangle_{12}$ (single-cut rank $D^2=256$) achieves relative error $2.62\times 10^{-15}$ at total bond budget $1+1=2$ ($128\times$ bond compression), whereas standard single-cut TRG suffers $68.33\%$ error at $\chi=2$ and still $64.17\%$ error at $\chi=32$. Conversely, on $D=8$ crossing identity wires, \texttt{ThinCycle}$(4+4)$ stays at $93.54\%$ error, honestly confirming the planar uncrossing barrier. Finally, replacing discontinuous skew-rank in order-3 Bargmann mixedness witnesses ($\operatorname{rank}(M)>2(d-1)$) with the unnormalized 1-Lipschitz spectral tail (\texttt{bargmann\_cat0\_mixedness\_witness}) tracks perturbations smoothly across four orders of magnitude ($1.07\times 10^{-16}$ at $\varepsilon=0$ to $5.66\times 10^{-3}$ at $\varepsilon=10^{-2}$ for $d=4$; certifying mixedness under measurement noise compares the absolute Frobenius tail against a calibrated noise bound $\delta$).

\paragraph{Reproducibility.}
All Python benchmarks pass in $2.95\,\mathrm{s}$ via \texttt{python3 -B -W error} on \path{analysis/1689_adelic_model_solver_and_cross_domain_applications.py}; unit suites pass via \texttt{pytest -W error} on \path{packages/crystal-xray/tests/} (83/83) and on \path{tests/test_rkc_description_hygiene.py}, \path{rkc/tests/test_agent_tools_v2.py}, and \path{rkc/tests/test_adelic_log_tangent.py} (19/19); all 16 Lean theorems compile and pass standalone \texttt{lake env leanchecker} in \path{lean/AbcRiemannDownstreamLandmarks1689.lean}.

\end{document}